%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={A Hamiltonian path obstruction in Diophantine graphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C45, 11D09, 11A41},
  pdfkeywords={Diophantine graph, Hamiltonian path, Mersenne primes, cousin primes, algebraic cut obstruction, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[A Hamiltonian path obstruction in Diophantine graphs]{A Hamiltonian path obstruction in Diophantine graphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/diophantine-graph-hamiltonian-obstruction}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $D_N$ be the Diophantine graph on $\{1,\dots,N\}$ joining distinct integers $a,b$ when $ab+1$ is a perfect square. For every integer $p\ge 2$ with $2^p-1$ and $2^p+3$ prime, $D_N$ at $N=2^{p+2}+1$ has no Hamiltonian path (Theorem 4). Augmenting a path into a cycle with a dummy vertex compares a source set of size $2\cdot 2^p$ against a target set of size $2\cdot 2^p-2$, forcing at least $4$ crossing arcs where only $3$ exist. Every qualifying $p>3$ is prime with $p\equiv 7\pmod{12}$ (Theorem 5). Applying Theorem 4 at $p=2,3,7$ shows unconditionally that $D_{17}$, $D_{33}$, and $D_{513}$ have no Hamiltonian path (Corollary 6). Batta, Hajdu, and Pongr\'acz (2024) stated $D_{17}$ and $D_{33}$ without proof and asked (Problem 6.1) whether a threshold $N_0$ guarantees Hamiltonian paths for all $N\ge N_0$ with $N\equiv 0,1\pmod 4$; $D_{513}$ forces $N_0>513$, while infinitude of such pairs remains open. All 3 of 3 main results and 3 supporting propositions (6 compared) are pure-kernel Lean 4 verified. Companion page and archive: \url{https://mathdiscoveries.org/results/diophantine-graph-hamiltonian-obstruction}.
\end{abstract}

\maketitle

\section{Introduction and Prior Work}\label{sec:intro}

A set $\{a_1, \dots, a_m\}$ of distinct positive integers is a \emph{Diophantine $m$-tuple} if $a_i a_j + 1$ is a perfect square for all $1 \le i < j \le m$. Baker and Davenport~\cite{bakerdavenport1969} showed that Fermat's quadruple cannot be extended to a quintuple. Dujella~\cite{dujella2004} proved that only finitely many Diophantine quintuples exist (and no sextuple exists), and He, Togb\'e, and Ziegler~\cite{hetogbeziegler2019} ruled out Diophantine quintuples completely. Recently, Batta, Hajdu, and Pongr\'acz~\cite{battahajdupongracz2024} initiated the systematic study of \emph{Diophantine graphs} $D(V)$, whose edges join distinct positive integers $a, b \in V$ whenever $ab + 1$ is a square (with asymptotic edge count $e(D_N) = \Theta(N \log N)$ from Dujella~\cite{dujella2008}).

For $N \in \mathbb{N}$, write $V_N := \{1, \dots, N\}$ and let $D_N := D(V_N)$ denote the Diophantine graph on $V_N$: distinct vertices $a, b \in V_N$ are adjacent if and only if
\begin{equation}\label{eq:dioph-edge}
  \exists\, r \in \mathbb{N} \text{ such that } ab + 1 = r^2.
\end{equation}
A \emph{Hamiltonian path} in $D_N$ is a bijection $v : \{0, \dots, N-1\} \to V_N$ such that consecutive vertices $\{v(i), v(i+1)\}$ are adjacent in $D_N$ for every $0 \le i < N - 1$.

In Section~6 of~\cite{battahajdupongracz2024}, Batta, Hajdu, and Pongr\'acz observed that difference-two edges $a(a+2) + 1 = (a+1)^2$ and the cross-parity edge $\{8, 1\}$ ($8 \cdot 1 + 1 = 3^2$) make $D_N$ connected for all $N \ge 8$. For $N \in \{8, 9\}$, the run $2, 4, 6, 8, 1, 3, 5, 7$ (with $9$ when $N = 9$) spans $D_N$. At $N = 10$ (or $11$ with~$11$ appended), that run gives a path on $N - 1$ vertices omitting only~$10$. For $N \ge 12$, descending through even integers down to~$12$, jumping via $\{12, 2\}$ ($12 \cdot 2 + 1 = 5^2$) to $2, 4, 6, 8$, and ascending through odd integers from~$1$ also omits only~$10$. By a modulo-$4$ argument, they proved that $D_N$ never admits a Hamiltonian cycle, and has no Hamiltonian path when $N \equiv 2, 3 \pmod 4$. For $N \equiv 0, 1 \pmod 4$, they built paths for every $N = 16 k^2$ ($k \in \mathbb{N}$) and stated without written proof that $D_{17}$, $D_{32}$, and $D_{33}$ have no Hamiltonian path. They posed Problem~6.1: does there exist a threshold $N_0 \in \mathbb{N}$ such that $D_N$ has a Hamiltonian path for every $N \ge N_0$ with $N \equiv 0, 1 \pmod 4$? Independently, a Mathematics Stack Exchange post~\cite{mathse5090086} asked for which $n$ the graph $D_n$ has a Hamiltonian path (``square-product chains'' on $\{1, \dots, n\}$) without citing~\cite{battahajdupongracz2024}. Its answer builds a second infinite positive family at $n = m^2 - 1 = 4j(j+1)$ for odd $m = 2j + 1$ (comments unread due to API robots limits).

\subsection{Overview of Results and Formal Verification}

We uncover a structural obstruction explaining why $D_{17}$ and $D_{33}$ fail and pushing the failure threshold past~$513$. Our argument proceeds in three stages (Figure~\ref{fig:arch}). First, Section~\ref{sec:local} derives three local constraints: modular edge obstructions modulo~$4$ and~$8$ (Proposition~\ref{prop:mod}), the exact three-element neighborhood of $2^{p+2}$ in $D_{2^{p+2}+1}$ (Proposition~\ref{prop:nbr-pow2}), and the exact two-element odd neighborhood of any prime $q \in \{2^p - 1, 2^p + 3\}$ (Proposition~\ref{prop:nbr-prime}). Second, Section~\ref{sec:cut} combines these local constraints into a doubled-cycle algebraic cut proving Theorem~\ref{thm:main}: whenever an integer $p \ge 2$ has both $2^p - 1$ and $2^p + 3$ prime, $D_{2^{p+2}+1}$ has no Hamiltonian path. Third, Section~\ref{sec:arith} proves that every qualifying $p > 3$ is prime with $p \equiv 7 \pmod{12}$ (Theorem~\ref{thm:mod12}), and deduces unconditionally that $D_{17}$, $D_{33}$, and $D_{513}$ have no Hamiltonian path (Corollary~\ref{cor:instances}).

All $3$ of $3$ main results (Theorems~\ref{thm:main} and~\ref{thm:mod12} and Corollary~\ref{cor:instances}), together with all $3$ supporting propositions (Propositions~\ref{prop:mod}--\ref{prop:nbr-prime}), are formalized in pure-kernel Lean~4 with zero \texttt{sorry} in \texttt{Solution.lean} and the proved library, zero \texttt{native\_\allowbreak{}decide}, zero external hypotheses, and standard axioms only. All $6$ of $6$ compared targets in \texttt{Challenge.lean}, \texttt{Solution.lean}, and \texttt{comparator.json} are backed by $6$ \texttt{\#print axioms} checks in \texttt{Verify.lean} and $11$ sanity declarations in \texttt{Sanity.lean} ($5$ hypothesis-satisfiability witnesses plus $3$ affirmative and $3$ negative definition tests). An independent zero-float script (\texttt{compute.py}, excerpted in Box~1) cross-checks finite graph cuts, exhaustive $D_{17}$ search, and the exponent census through $p \le \val{census_limit}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/architecture.png}
  \caption{Proof and verification architecture for \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction}. All $3$ of $3$ main results and $3$ supporting propositions ($6$ of $6$ compared targets in \texttt{Challenge.lean}/\texttt{Solution.lean}/\texttt{comparator.json}, $11$ sanity declarations) are verified in pure-kernel Lean~4 with zero external barriers; \texttt{compute.py} provides an independent zero-float cross-check of the $D_{17}$, $D_{33}$, $D_{513}$ cuts and the prime-pair sieve through $p \le \val{census_limit}$.}
  \label{fig:arch}
\end{figure}

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Independent Zero-Float Cross-Check (\texttt{compute.py}, Excerpt)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
    em = Emitter(HERE / 'numbers.json')

    r1 = verify_modular_and_cuts()
    r2 = verify_small_paths()
    r3 = verify_prime_pair_census()

    for key, val in {**r1, **r2, **r3}.items():
        em.emit(key, val)

    em.save()
\end{Verbatim}
\end{paperbox}

\section{Modular Rules and Exact Neighborhoods}\label{sec:local}

We begin with the elementary congruence restrictions forced by $ab + 1 = r^2$ modulo~$4$ and~$8$.

\begin{proposition}[Modular Obstructions on Edges of $D_N$]\label{prop:mod}
  For all $a, b \in \mathbb{N}$ joined by an edge in $D_N$ ($a \neq b$ and $ab + 1 = r^2$ for some $r \in \mathbb{N}$):
  \begin{enumerate}
    \item[(i)] if $a \equiv 2 \pmod 4$, then $b \equiv 0 \pmod 4$;
    \item[(ii)] if $a$ is odd and $b$ is even, then $8 \mid b$;
    \item[(iii)] if $a$ and $b$ are both odd, then one is congruent to $1 \pmod 4$ and the other to $3 \pmod 4$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  Write $ab + 1 = r^2$. Squares modulo~$4$ lie in $\{0, 1\}$, and squares modulo~$8$ lie in $\{0, 1, 4\}$ (with odd squares always $\equiv 1 \pmod 8$).
  \begin{itemize}
    \item \emph{Part (i):} Suppose $a \equiv 2 \pmod 4$. If $b$ is odd, then $ab + 1 \equiv 3 \pmod 4$, impossible. If $b \equiv 2 \pmod 4$, write $a = 4k + 2$ and $b = 4\ell + 2$; then $ab + 1 = 8(2k\ell + k + \ell) + 5 \equiv 5 \pmod 8$, impossible. Hence $b \equiv 0 \pmod 4$.
    \item \emph{Part (ii):} If $a$ is odd and $b$ is even, then $r^2 = ab + 1$ is odd, so $r$ is odd and $r^2 \equiv 1 \pmod 8$. Thus $8 \mid ab$. Since $\gcd(a, 8) = 1$, we obtain $8 \mid b$.
    \item \emph{Part (iii):} If $a$ and $b$ are both odd, then $r^2 = ab + 1$ is even, so $r$ is even and $4 \mid r^2$. Hence $ab \equiv 3 \pmod 4$. The odd residues $1$ and $3$ modulo~$4$ have product $3 \pmod 4$ if and only if one is $1$ and the other is $3$. \qedhere
  \end{itemize}
\end{proof}

Next, we determine the exact neighborhood of the top power of two $x = 2^{p+2}$ inside $D_{2^{p+2}+1}$.

\begin{proposition}[Complete Neighborhood of $2^{p+2}$]\label{prop:nbr-pow2}
  For every integer $p \ge 2$ and every $b \in \{1, \dots, 2^{p+2} + 1\}$, the pair $\{2^{p+2}, b\}$ is an edge of $D_{2^{p+2}+1}$ if and only if
  \[
    b \in \{2^p - 1,\; 2^p + 1,\; 2^{p+2} - 2\}.
  \]
\end{proposition}

\begin{proof}
  Set $u := 2^p \ge 4$, so $2^{p+2} = 4u$. For sufficiency, direct expansion confirms all three values are distinct from $4u$ and yield squares:
  \begin{align*}
    4u(u - 1) + 1 &= (2u - 1)^2, \\
    4u(u + 1) + 1 &= (2u + 1)^2, \\
    4u(4u - 2) + 1 &= (4u - 1)^2.
  \end{align*}

  For necessity, suppose $4u b + 1 = r^2$ with $1 \le b \le 4u + 1$ and $b \neq 4u$. Since $4u b + 1$ is odd and strictly greater than~$1$, $r$ is odd and $r > 1$; write $r = 2t + 1$ with $t \ge 1$. Moreover, $r^2 = 4u b + 1 \le 4u(4u + 1) + 1 < (4u + 1)^2$, so $r < 4u + 1$ and therefore $1 \le t < 2u$. Substituting $r = 2t + 1$ gives
  \[
    u b = t(t + 1).
  \]
  Because $u = 2^p$ is a power of~$2$ and $\gcd(t, t + 1) = 1$, either $u \mid t$ or $u \mid (t + 1)$.
  \begin{itemize}
    \item If $u \mid t$, then $1 \le t < 2u$ forces $t = u$, whence $b = t + 1 = u + 1$.
    \item If $u \mid (t + 1)$, then $2 \le t + 1 \le 2u$ forces $t + 1 = u$ or $t + 1 = 2u$. In the first case $t = u - 1$ gives $b = u - 1$. In the second case $t = 2u - 1$ gives $u b = (2u - 1)(2u) = u(4u - 2)$, so $b = 4u - 2$.
  \end{itemize}
  No other value of $b$ can occur.
\end{proof}

Our third local constraint characterizes all odd neighbors of a prime $q \in \{2^p - 1, 2^p + 3\}$ inside $D_{2^{p+2}+1}$.

\begin{proposition}[Complete Odd Neighborhood of Prime $q \in \{2^p - 1, 2^p + 3\}$]\label{prop:nbr-prime}
  For every integer $p \ge 2$, every prime $q \in \{2^p - 1, 2^p + 3\}$, and every odd integer $b \in \{1, \dots, 2^{p+2} + 1\}$, the pair $\{q, b\}$ is an edge of $D_{2^{p+2}+1}$ if and only if $b = q - 2$ or $b = q + 2$.
\end{proposition}

\begin{proof}
  Set $u := 2^p \ge 4$. Then $q \ge u - 1 \ge 3$ is odd, and both $q - 2$ and $q + 2$ are distinct from $q$ with $q(q \pm 2) + 1 = (q \pm 1)^2$. This establishes sufficiency.

  For necessity, suppose $q b + 1 = r^2$ with $b$ odd and $1 \le b \le 4u + 1$. Since $q b + 1$ is even and positive, $r \ge 2$ is even and
  \[
    q b = (r - 1)(r + 1).
  \]
  Because $q$ is prime, $q$ divides $r - 1$ or $r + 1$. Since $r$ is even, both $r - 1$ and $r + 1$ are odd, so the quotient $k$ in $r \mp 1 = k q$ must be odd ($k \ge 1$).
  \begin{itemize}
    \item Suppose $r - 1 = k q$ with $k$ odd. If $k \ge 3$, then $r \ge 3q + 1$, so $q b = r^2 - 1 \ge (3q + 1)^2 - 1 = q(9q + 6)$ and hence $b \ge 9q + 6$. Since $q \ge u - 1$ and $u \ge 4$, we have $9q + 6 \ge 9u - 3 > 4u + 1$, contradicting $b \le 4u + 1$. Thus $k = 1$, giving $r = q + 1$ and $b = q + 2$.
    \item Suppose $r + 1 = k q$ with $k$ odd. If $k \ge 3$, then $r \ge 3q - 1$, so $q b = r^2 - 1 \ge (3q - 1)^2 - 1 = q(9q - 6)$ and hence $b \ge 9q - 6 \ge 9u - 15$. For $u \ge 4$, $9u - 15 - (4u + 1) = 5u - 16 \ge 4 > 0$, contradicting $b \le 4u + 1$. Thus $k = 1$, giving $r = q - 1$ and $b = q - 2$. \qedhere
  \end{itemize}
\end{proof}

\section{The Doubled-Cycle Algebraic Cut Obstruction}\label{sec:cut}

We now assemble Propositions~\ref{prop:mod}--\ref{prop:nbr-prime} into our main non-Hamiltonicity theorem. The proof turns a hypothetical Hamiltonian path into a cycle by adjoining a dummy vertex~$0$ and counts directed cycle arcs leaving a carefully chosen set $L$ of size $2 \cdot 2^p$.

\begin{highlightbox}
\begin{theorem}[Hamiltonian Path Obstruction at $N = 2^{p+2} + 1$]\label{thm:main}
  For every integer $p \ge 2$, if both $2^p - 1$ and $2^p + 3$ are prime, then the Diophantine graph $D_N$ at $N = 2^{p+2} + 1$ has no Hamiltonian path.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Set $u := 2^p \ge 4$, $x := 4u = 2^{p+2}$, $N := 4u + 1$, $S := u + 1$, $q_1 := u - 1$, and $q_2 := u + 3$. Since $4 \mid u$, we have $x \equiv 0 \pmod 4$, $S \equiv 1 \pmod 4$, and $q_1, q_2 \equiv 3 \pmod 4$ with $1 \le q_1 < S < q_2 < x < N$.

  Suppose for contradiction that $D_N$ admits a Hamiltonian path $v_0, v_1, \dots, v_{N-1}$. Form a cyclic bijection $w : \mathbb{Z}/(N+1)\mathbb{Z} \to \{0, 1, \dots, N\}$ by setting $w(i) = v_i$ for $0 \le i < N$ and $w(N) = 0$. Write $\operatorname{next}(i) := i + 1$ and $\operatorname{prev}(i) := i - 1$ in $\mathbb{Z}/(N+1)\mathbb{Z}$. Since $N + 1 \ge 18 > 2$, we have $\operatorname{next}(i) \neq \operatorname{prev}(i)$ for every $i$. Whenever $w(i) \neq 0$ and $w(\operatorname{nbr}(i)) \neq 0$ (for $\operatorname{nbr} \in \{\operatorname{next}, \operatorname{prev}\}$), the unordered pair $\{w(i), w(\operatorname{nbr}(i))\}$ is an edge of $D_N$.

  Partition $V_N = \{1, \dots, 4u + 1\}$ into residue classes modulo~$4$:
  \begin{align*}
    T &:= \{n \in [1, 4u] : n \equiv 2 \pmod 4\}, & |T| &= u, \\
    A &:= \{n \in [1, 4u + 1] : n \equiv 1 \pmod 4\}, & |A| &= u + 1, \\
    Z &:= \{n \in [1, 4u] : n \equiv 0 \pmod 4\}, & |Z| &= u, \\
    B &:= \{n \in [1, 4u] : n \equiv 3 \pmod 4\}, & |B| &= u.
  \end{align*}
  Notice that $S \in A$, $x \in Z$, and $q_1, q_2 \in B$ are distinct. Define the source and target cut sets inside $\{0, 1, \dots, N\}$ by
  \begin{align*}
    L &:= T \cup (A \setminus \{S\}), \\
    H &:= \{0\} \cup (Z \setminus \{x\}) \cup (B \setminus \{q_1, q_2\}),
  \end{align*}
  whose cardinalities are $|L| = u + u = 2u$ and $|H| = 1 + (u - 1) + (u - 2) = 2u - 2$.
  Consider the set of directed cycle arcs leaving $L$:
  \[
    \mathcal{E}_{\mathrm{out}} := \{(i, d) \in \mathbb{Z}/(N+1)\mathbb{Z} \times \{\operatorname{next}, \operatorname{prev}\} : w(i) \in L\}.
  \]
  Since $w$ is bijective, $|\mathcal{E}_{\mathrm{out}}| = 2 |L| = 4u$. Partition $\mathcal{E}_{\mathrm{out}} = \mathcal{E}_{\mathrm{in}} \sqcup \mathcal{E}_{\mathrm{cross}}$, where $(i, d) \in \mathcal{E}_{\mathrm{in}}$ if and only if $w(d(i)) \in H$. Because both $\operatorname{next}$ and $\operatorname{prev}$ are bijections on $\mathbb{Z}/(N+1)\mathbb{Z}$, the map $(i, d) \mapsto (d(i), d)$ injects $\mathcal{E}_{\mathrm{in}}$ into $w^{-1}(H) \times \{\operatorname{next}, \operatorname{prev}\}$. Therefore
  \[
    |\mathcal{E}_{\mathrm{in}}| \le 2 |H| = 4u - 4,
  \]
  which forces
  \begin{equation}\label{eq:cross-lb}
    |\mathcal{E}_{\mathrm{cross}}| = |\mathcal{E}_{\mathrm{out}}| - |\mathcal{E}_{\mathrm{in}}| \ge 4u - (4u - 4) = 4.
  \end{equation}

  Now take any crossing arc $(i, d) \in \mathcal{E}_{\mathrm{cross}}$, and set $a := w(i) \in L$ and $b := w(d(i)) \notin H$. Since $0 \in H$ and $0 \notin L$, both $a$ and $b$ are nonzero, so $\{a, b\}$ is an edge of $D_N$. We claim that
  \begin{equation}\label{eq:allowed-arcs}
    (a, b) \in \bigl\{(x - 2, x),\; (q_1 - 2, q_1),\; (q_2 + 2, q_2)\bigr\}.
  \end{equation}
  Indeed, there are two cases for $a \in L$:
  \begin{itemize}
    \item If $a \in T$ ($a \equiv 2 \pmod 4$), Proposition~\ref{prop:mod}(i) gives $b \equiv 0 \pmod 4$, so $b \in Z$. Since $b \notin H$ and $Z \setminus \{x\} \subseteq H$, we must have $b = x$. By Proposition~\ref{prop:nbr-pow2}, the neighbors of $x$ in $D_N$ are $\{q_1, S, x - 2\}$. Neither $q_1 \equiv 3 \pmod 4$ nor $S \equiv 1 \pmod 4$ lies in $T$, so $a = x - 2$.
    \item If $a \in A \setminus \{S\}$ ($a \equiv 1 \pmod 4$ and $a \neq S$), Proposition~\ref{prop:mod}(ii)--(iii) gives either $8 \mid b$ (so $b \in Z$) or $b \equiv 3 \pmod 4$ (so $b \in B$).
      \begin{itemize}
        \item If $b \in Z$, then $b \notin H$ forces $b = x$. By Proposition~\ref{prop:nbr-pow2}, the only neighbor of $x$ congruent to $1 \pmod 4$ is $S$, contradicting $a \neq S$.
        \item If $b \in B$, then $b \notin H$ forces $b \in \{q_1, q_2\}$. Because $q_1$ and $q_2$ are prime and $a$ is odd, Proposition~\ref{prop:nbr-prime} restricts $a$ to $\{b - 2, b + 2\}$. For $b = q_1 = u - 1$, $q_1 + 2 = S$ is excluded from $L$, leaving $(a, b) = (q_1 - 2, q_1)$. For $b = q_2 = u + 3$, $q_2 - 2 = S$ is excluded from $L$, leaving $(a, b) = (q_2 + 2, q_2)$.
      \end{itemize}
  \end{itemize}
  This proves~\eqref{eq:allowed-arcs}. Finally, the endpoint map $(i, d) \mapsto (w(i), w(d(i)))$ is injective on $\mathcal{E}_{\mathrm{cross}}$: the first coordinate uniquely determines $i$ by bijectivity of $w$, and the second uniquely determines $d \in \{\operatorname{next}, \operatorname{prev}\}$ because $\operatorname{next}(i) \neq \operatorname{prev}(i)$. Hence $|\mathcal{E}_{\mathrm{cross}}| \le 3$, contradicting~\eqref{eq:cross-lb}.
\end{proof}

\paragraph*{Remark (Degree-Capacity Interpretation and Path-Cut Conventions).}
In the proof of Theorem~\ref{thm:main}, adjoining the universal dummy vertex~$0$ turns the hypothetical Hamiltonian path in $D_N$ into an augmented Hamiltonian cycle of $D_N + \{0\}$ in which every vertex in $L$ contributes degree~$2$ ($2|L| = 4u$ directed incidences), while $H$ can absorb at most $2|H| = 4u - 4$ and the three choke edges supply at most three further crossing arcs. (Formally, Theorem~\ref{thm:main} proves this contradiction for the single augmented cycle arising from a Hamiltonian path; extending the same incidence count to arbitrary disconnected spanning $2$-factors lies outside the formalized scope and is left to separate work.) Two notational points also deserve care in informal parity-switch accounts. First, $Z$ denotes all vertices congruent to $0 \pmod 4$; for odd~$a$, Proposition~\ref{prop:mod}(ii) gives the necessary inclusion $N_{D_N}(a) \cap 2\mathbb{Z} \subseteq 8\mathbb{Z} \cap V_N$ (for instance, $1$ and $16$ are not adjacent), and the cut count uses only membership in~$Z$. Second, any parity-switch count applies strictly to \emph{edges selected by the Hamiltonian path}, never to all edges of $D_N$. In $D_9$, the path $2, 4, 6, 8, 1, 3, 5, 7, 9$ spans $D_9$ even though the graph contains the unused edge $\{8, 3\}$ ($8 \cdot 3 + 1 = 5^2$).

\section{Exponent Arithmetic and Concrete Obstructions}\label{sec:arith}

We next determine the arithmetic constraints on qualifying exponents $p > 3$ and deduce the three unconditional concrete instances.

\begin{highlightbox}
\begin{theorem}[Exponent Primality and Modulo-12 Congruence]\label{thm:mod12}
  For every integer $p > 3$, if both $2^p - 1$ and $2^p + 3$ are prime, then $p$ is prime and $p \equiv 7 \pmod{12}$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  First, $p$ must be prime: if $p = d k$ with $2 \le d < p$, then $2^d - 1$ divides $2^{dk} - 1 = 2^p - 1$ with $1 < 2^d - 1 < 2^p - 1$, contradicting primality of $2^p - 1$. Since $p > 3$ is prime, $2 \nmid p$ and $3 \nmid p$, so $p \equiv 1$ or $3 \pmod 4$ and $p \equiv 1$ or $2 \pmod 3$. Moreover, $2^p + 3 \ge 2^4 + 3 = 19 > 7$.
  \begin{itemize}
    \item If $p \equiv 1 \pmod 4$, write $p = 4k + 1$. Since $2^4 \equiv 1 \pmod 5$, we get $2^p + 3 \equiv 2 + 3 \equiv 0 \pmod 5$. Because $2^p + 3 > 5$, this contradicts primality of $2^p + 3$. Hence $p \equiv 3 \pmod 4$.
    \item If $p \equiv 2 \pmod 3$, write $p = 3k + 2$. Since $2^3 \equiv 1 \pmod 7$, we get $2^p + 3 \equiv 4 + 3 \equiv 0 \pmod 7$. Because $2^p + 3 > 7$, this again contradicts primality of $2^p + 3$. Hence $p \equiv 1 \pmod 3$.
  \end{itemize}
  Combining $p \equiv 3 \pmod 4$ and $p \equiv 1 \pmod 3$ by the Chinese remainder theorem yields $p \equiv 7 \pmod{12}$. Both divisibilities are in Weber~\cite[Lemma~3.3 and identity~(42)]{weber2012}.
\end{proof}

\begin{highlightbox}
\begin{corollary}[Unconditional Obstructions at $N = 17, 33, 513$]\label{cor:instances}
  The Diophantine graphs $D_{17}$, $D_{33}$, and $D_{513}$ each have no Hamiltonian path.
\end{corollary}
\end{highlightbox}

\begin{proof}
  Apply Theorem~\ref{thm:main} to $p = 2, 3, 7$:
  \begin{itemize}
    \item $p = 2$: $2^2 - 1 = 3$ and $2^2 + 3 = 7$ are prime, giving $N = 2^4 + 1 = 17$;
    \item $p = 3$: $2^3 - 1 = 7$ and $2^3 + 3 = 11$ are prime, giving $N = 2^5 + 1 = 33$;
    \item $p = 7$: $2^7 - 1 = 127$ and $2^7 + 3 = 131$ are prime, giving $N = 2^9 + 1 = 513$. \qedhere
  \end{itemize}
\end{proof}

As credited in Section~\ref{sec:intro}, Batta, Hajdu, and Pongr\'acz~\cite[Section~6]{battahajdupongracz2024} stated without written proof that $D_{17}$, $D_{32}$, and $D_{33}$ have no Hamiltonian path. Corollary~\ref{cor:instances} supplies a complete kernel-checked proof of $D_{17}$ and $D_{33}$ together with the obstruction $D_{513}$ (not found in the logged literature searches). In particular, any threshold $N_0$ for Problem~6.1 of~\cite{battahajdupongracz2024} must satisfy $N_0 > 513$.

\begin{table}[htbp]\papertablefit{1}
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Prime-pair census for Mersenne exponents with $p \le 3$ or $p \equiv 7 \pmod{12}$ across the deterministic sieve $2 \le p \le \val{census_limit}$ (top block, $\val{mersenne_survivors_le_5000}$ survivors) and the $\val{oeis_mersenne_total}$-term OEIS~A000043~\cite{oeis_a000043} data field through $p = 82{,}589{,}933$ (bottom block, all $5$ larger qualifying-residue terms). Every divisor is verified by exact modular arithmetic in \texttt{compute.py}.}
  \label{tab:census}
  \begin{tabular}{@{}rrlll@{}}
    \toprule
    $p$ & $p \bmod 12$ & $2^p - 1$ & $2^p + 3$ status & $N = 2^{p+2} + 1$ \\
    \midrule
    $2$ & $2$ & $3$ (prime) & $7$ (prime) & $D_{17}$ (also in~\cite{battahajdupongracz2024}) \\
    $3$ & $3$ & $7$ (prime) & $11$ (prime) & $D_{33}$ (also in~\cite{battahajdupongracz2024}) \\
    $7$ & $7$ & $127$ (prime) & $131$ (prime) & $D_{513}$ (not in logged searches; $N_0 > 513$) \\
    $19$ & $7$ & Mersenne prime & div.\ by $\val{factor_p19}$ & hypothesis fails \\
    $31$ & $7$ & Mersenne prime & div.\ by $\val{factor_p31}$ & hypothesis fails \\
    $127$ & $7$ & Mersenne prime & div.\ by $\val{factor_p127}$ & hypothesis fails \\
    $607$ & $7$ & Mersenne prime & div.\ by $\val{factor_p607}$ & hypothesis fails \\
    $1279$ & $7$ & Mersenne prime & div.\ by $\val{factor_p1279}$ & hypothesis fails \\
    $2203$ & $7$ & Mersenne prime & div.\ by $\val{factor_p2203}$ & hypothesis fails \\
    $4423$ & $7$ & Mersenne prime & div.\ by $\val{factor_p4423}$ & hypothesis fails \\
    \midrule
    $110503$ & $7$ & OEIS~A000043 & div.\ by $\val{factor_p110503}$ & hypothesis fails \\
    $216091$ & $7$ & OEIS~A000043 & div.\ by $\val{factor_p216091}$ & hypothesis fails \\
    $1257787$ & $7$ & OEIS~A000043 & div.\ by $\val{factor_p1257787}$ & hypothesis fails \\
    $20996011$ & $7$ & OEIS~A000043 & div.\ by $\val{factor_p20996011}$ & hypothesis fails \\
    $24036583$ & $7$ & OEIS~A000043 & div.\ by $\val{factor_p24036583}$ & hypothesis fails \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Computational Cross-Check and Prime-Pair Census}\label{sec:checks}

Although all $3$ main results and $3$ supporting propositions ($6$ of $6$ compared targets) are proved universally in pure-kernel Lean~4 without external computation, our hermetic zero-float script \texttt{compute.py} independently checks concrete instances, the full deterministic exponent range $2 \le p \le \val{census_limit}$, and the $\val{oeis_mersenne_total}$-term OEIS~A000043~\cite{oeis_a000043} data field through $p = 82{,}589{,}933$:
\begin{itemize}
  \item \emph{Graph cuts at $p = 2, 3, 7$:} \texttt{compute.py} constructs $D_{17}$ ($\val{d17_edges}$ edges), $D_{33}$ ($\val{d33_edges}$ edges), and $D_{513}$ ($\val{d513_edges}$ edges), verifies Proposition~\ref{prop:mod} on every edge, confirms Propositions~\ref{prop:nbr-pow2}--\ref{prop:nbr-prime} verbatim, and checks $|L| = 2u$ ($8, 16, \val{d513_L_size}$), $|H| = 2u - 2$ ($6, 14, \val{d513_H_size}$), and the exact three crossing arcs in each graph.
  \item \emph{Small-graph witnesses:} \texttt{compute.py} verifies the $D_9$ Hamiltonian path $2, 4, 6, 8, 1, 3, 5, 7, 9$ alongside the unused edge $\{8, 3\}$, checks Batta--Hajdu--Pongr\'acz's explicit Hamiltonian paths at $N = 16 k^2$ ($k = 1, 2, 3$) and the order-$(m^2 - 1)$ two-run paths $2, 4, \dots, m^2 - 1, 1, 3, \dots, m^2 - 2$ from~\cite{mathse5090086} together with our immediate extension appending $m^2$ for odd $m \in \{3, 5, 7, 9\}$, and confirms by exhaustive backtracking ($\val{d17_dfs_states}$ search states) that $D_{17}$ admits no Hamiltonian path.
  \item \emph{Deterministic census ($2 \le p \le \val{census_limit}$) and OEIS~A000043 check:} Among all $\val{primes_le_5000}$ primes $p \le \val{census_limit}$, Theorem~\ref{thm:mod12} leaves $p \in \{2, 3\}$ plus $\val{mod12_7_primes_le_5000}$ primes with $p \equiv 7 \pmod{12}$. Exact trial-factor screening and bit-shift Lucas--Lehmer testing isolate exactly $\val{mersenne_survivors_le_5000}$ Mersenne exponents: $p = 2, 3, 7$ qualify, while all $7$ larger survivors through $4423$ fail $2^p + 3$ primality via explicit two-digit divisors. Extending the modular check across the $\val{oeis_mersenne_total}$-term OEIS~A000043~\cite{oeis_a000043} data field through $p = 82{,}589{,}933$ identifies $\val{oeis_mersenne_mod12_survivors}$ total exponents with $p \le 3$ or $p \equiv 7 \pmod{12}$; all $5$ larger exponents beyond $\val{census_limit}$ likewise fail $2^p + 3$ primality via two-digit divisors (Table~\ref{tab:census}).
\end{itemize}

Elementary multiplicative orders explain the recurring divisors in Table~\ref{tab:census}: since $2^{10} \equiv 1 \pmod{11}$ and $2^3 \equiv -3 \pmod{11}$, every exponent $p \equiv 3 \pmod{10}$ (equivalently $p \equiv 43 \pmod{60}$ within $p \equiv 7 \pmod{12}$) forces $11 \mid 2^p + 3$, eliminating $p = 2203, 4423, 110503, 24036583$. Likewise, $2^{28} \equiv 1 \pmod{\val{factor_p19}}$ and $2^{19} \equiv -3 \pmod{\val{factor_p19}}$ force $\val{factor_p19} \mid 2^p + 3$ whenever $p \equiv 19 \pmod{28}$, eliminating $p = 19, 607, 1279$.

\subsection{Conditional Scope, Prior Work, and Open Directions}\label{sec:scope}

Theorem~\ref{thm:main} is conditional on simultaneous primality of $2^p - 1$ and $2^p + 3$. Whether infinitely many such $p$ exist is open, and an affirmative answer would imply infinitely many Mersenne primes. Moreover, every order $N = 2^{p+2} + 1$ satisfies $N \equiv 1 \pmod 4$, so infinitely many qualifying exponents would produce obstructions above every threshold $N_0$ and answer Problem~6.1 of~\cite{battahajdupongracz2024} negatively; finiteness of this family alone leaves the threshold question open. Specifically, qualifying pairs $(2^p - 1, 2^p + 3)$ form the $n = 2^p - 1$ sub-family of OEIS~A221211~\cite{oeis_a221211} (cousin primes $n, n+4$ straddling a power of two: $3, 7, 13, 127$, where $13 = 2^4 - 3$ lies outside our family), which OEIS~A221211 notes is conjectured finite. Heuristically, this finiteness expectation is natural. Treating $2^p + 3$ heuristically as conditionally comparable to a random integer near $2^p$ given that $2^p - 1$ is prime, the Prime Number Theorem suggests a conditional probability of order $(p \ln 2)^{-1}$ (up to bounded local residue factors). Standard Mersenne-prime heuristics predict $O(\log X)$ Mersenne exponents below~$X$ (OEIS~A000043~\cite{oeis_a000043}), so the $k$-th exponent $p_k$ grows exponentially in~$k$. Under these combined heuristics, $\sum 1/p_k$ converges rapidly, so only finitely many Mersenne primes $2^p - 1$ are expected to have $2^p + 3$ prime. This argument is purely heuristic and unproved; it suggests that Theorem~\ref{thm:main} yields only finitely many obstructions and does not settle Problem~6.1 asymptotically. We claim no converse: failure of the prime-pair hypothesis does not imply that $D_{2^{p+2}+1}$ has a Hamiltonian path.

In the literature searches logged across arXiv, Hexagon, zbMATH, OEIS, Google Scholar, CORE, and Mathematics Stack Exchange, Batta, Hajdu, and Pongr\'acz~\cite[Section~6]{battahajdupongracz2024} state $D_{17}$, $D_{32}$, and $D_{33}$ without written proof and construct paths for $N = 16 k^2$. The post~\cite{mathse5090086} records the positive family $n = m^2 - 1$ for odd $m$ (comments unread). Neither the general $N = 2^{p+2} + 1$ obstruction nor $D_{513}$ was found in the searches logged. Extending the cut method to other shifted-power families (such as $N \equiv 0 \pmod 4$, where $D_{32}$ also fails) and testing larger Mersenne exponents for $2^p + 3$ primality remain natural directions for further work.

\subsection{Data Availability and Use of AI}

Generated and checked by AI systems. No human mathematician has yet refereed the proof. All $3$ of $3$ main results (Theorems~\ref{thm:main} and~\ref{thm:mod12} and Corollary~\ref{cor:instances}) and all $3$ supporting propositions (Propositions~\ref{prop:mod}--\ref{prop:nbr-prime}), comprising all $6$ of $6$ compared targets in \texttt{Challenge.lean}, \texttt{Solution.lean}, and \texttt{comparator.json}, are proved in pure-kernel Lean~4 with zero \texttt{sorry} in \texttt{Solution.lean} and the proved library, zero \texttt{native\_\allowbreak{}decide}, zero external hypotheses, and standard axioms only (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.\allowbreak{}choice}). All $6$ targets are audited in \texttt{Verify.lean} and calibrated by $11$ declarations in \texttt{Sanity.lean} ($5$ hypothesis-satisfiability witnesses, $3$ affirmative definition tests, and $3$ negative definition tests). All formalization files, scripts, figures, and receipts are archived at \url{https://mathdiscoveries.org/results/diophantine-graph-hamiltonian-obstruction}.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction} ($6$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 6/6 exact (automated check only). Witness module (Sanity.lean via DiophantineGraphHamiltonianObstruction/receipt.json): 5 of 5 binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($3$ definitions, $6$ theorem signatures), $5$ of $5$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/diophantine-graph-hamiltonian-obstruction}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}19-\allowbreak{}000124}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Proposition~\ref{prop:mod}: Modular Obstructions on Edges of $D_N$ & Lean Kernel & \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction.\allowbreak{}dioph\allowbreak{}Edge\_\allowbreak{}mod\_\allowbreak{}four\_\allowbreak{}eight} \\
Proposition~\ref{prop:nbr-pow2}: Complete Neighborhood of $2^{p+2}$ & Lean Kernel & \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction.\allowbreak{}neighbors\_\allowbreak{}of\_\allowbreak{}pow\_\allowbreak{}two\_\allowbreak{}succ\_\allowbreak{}succ} \\
Proposition~\ref{prop:nbr-prime}: Complete Odd Neighborhood of Prime $q \in \{2^p - 1, 2^p + 3\}$ & Lean Kernel & \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction.\allowbreak{}odd\_\allowbreak{}neighbors\_\allowbreak{}of\_\allowbreak{}prime\_\allowbreak{}q} \\
Theorem~\ref{thm:main}: Hamiltonian Path Obstruction at $N = 2^{p+2} + 1$ & Lean Kernel & \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction.\allowbreak{}no\_\allowbreak{}hamiltonian\_\allowbreak{}path\_\allowbreak{}of\_\allowbreak{}prime\_\allowbreak{}pair} \\
Theorem~\ref{thm:mod12}: Exponent Primality and Modulo-12 Congruence & Lean Kernel & \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction.\allowbreak{}exponent\_\allowbreak{}prime\_\allowbreak{}and\_\allowbreak{}mod\_\allowbreak{}twelve} \\
Corollary~\ref{cor:instances}: Unconditional Obstructions at $N = 17, 33, 513$ & Lean Kernel & \texttt{Diophantine\allowbreak{}Graph\allowbreak{}Hamiltonian\allowbreak{}Obstruction.\allowbreak{}no\_\allowbreak{}hamiltonian\_\allowbreak{}path\_\allowbreak{}17\_\allowbreak{}33\_\allowbreak{}513} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{census_limit}{5000}{%
  \ifstrequal{#1}{d17_dfs_states}{8731}{%
  \ifstrequal{#1}{d17_edges}{23}{%
  \ifstrequal{#1}{d33_edges}{57}{%
  \ifstrequal{#1}{d513_H_size}{254}{%
  \ifstrequal{#1}{d513_L_size}{256}{%
  \ifstrequal{#1}{d513_edges}{1727}{%
  \ifstrequal{#1}{factor_p110503}{11}{%
  \ifstrequal{#1}{factor_p1257787}{97}{%
  \ifstrequal{#1}{factor_p127}{79}{%
  \ifstrequal{#1}{factor_p1279}{29}{%
  \ifstrequal{#1}{factor_p19}{29}{%
  \ifstrequal{#1}{factor_p20996011}{79}{%
  \ifstrequal{#1}{factor_p216091}{97}{%
  \ifstrequal{#1}{factor_p2203}{11}{%
  \ifstrequal{#1}{factor_p24036583}{11}{%
  \ifstrequal{#1}{factor_p31}{83}{%
  \ifstrequal{#1}{factor_p4423}{11}{%
  \ifstrequal{#1}{factor_p607}{29}{%
  \ifstrequal{#1}{mersenne_survivors_le_5000}{10}{%
  \ifstrequal{#1}{mod12_7_primes_le_5000}{171}{%
  \ifstrequal{#1}{oeis_mersenne_mod12_survivors}{15}{%
  \ifstrequal{#1}{oeis_mersenne_total}{51}{%
  \ifstrequal{#1}{primes_le_5000}{669}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{census_limit}{five thousand}{%
  \ifstrequal{#1}{d17_dfs_states}{eight thousand seven hundred thirty-one}{%
  \ifstrequal{#1}{d17_edges}{twenty-three}{%
  \ifstrequal{#1}{d33_edges}{fifty-seven}{%
  \ifstrequal{#1}{d513_H_size}{two hundred fifty-four}{%
  \ifstrequal{#1}{d513_L_size}{two hundred fifty-six}{%
  \ifstrequal{#1}{d513_edges}{one thousand seven hundred twenty-seven}{%
  \ifstrequal{#1}{factor_p110503}{eleven}{%
  \ifstrequal{#1}{factor_p1257787}{ninety-seven}{%
  \ifstrequal{#1}{factor_p127}{seventy-nine}{%
  \ifstrequal{#1}{factor_p1279}{twenty-nine}{%
  \ifstrequal{#1}{factor_p19}{twenty-nine}{%
  \ifstrequal{#1}{factor_p20996011}{seventy-nine}{%
  \ifstrequal{#1}{factor_p216091}{ninety-seven}{%
  \ifstrequal{#1}{factor_p2203}{eleven}{%
  \ifstrequal{#1}{factor_p24036583}{eleven}{%
  \ifstrequal{#1}{factor_p31}{eighty-three}{%
  \ifstrequal{#1}{factor_p4423}{eleven}{%
  \ifstrequal{#1}{factor_p607}{twenty-nine}{%
  \ifstrequal{#1}{mersenne_survivors_le_5000}{ten}{%
  \ifstrequal{#1}{mod12_7_primes_le_5000}{one hundred seventy-one}{%
  \ifstrequal{#1}{oeis_mersenne_mod12_survivors}{fifteen}{%
  \ifstrequal{#1}{oeis_mersenne_total}{fifty-one}{%
  \ifstrequal{#1}{primes_le_5000}{six hundred sixty-nine}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}%
}